\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sep}{\operatorname{sep}}
\newcommand{\wt}{\rightharpoonup}

\title[Infinite equilateral sets]{Infinite equilateral sets in Banach spaces without $\ell_1$}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 25, 2026}

\begin{document}

\begin{abstract}
We prove that every infinite-dimensional Banach space containing no
isomorphic copy of $\ell_1$ contains an infinite equilateral set. In
particular, this holds for every equivalent norm on every infinite-dimensional
reflexive space. The main step is a perturbation result. If a normalized
weakly null sequence has limiting pairwise distance $\lambda>1$, a
subsequence can be perturbed by arbitrarily small prescribed errors to
a weakly null $\lambda$-equilateral sequence. We use common translations
of finite equilateral sets and a Baire category argument on a level set
of a convex function.
\end{abstract}

\maketitle

\section{Introduction}

We work over the real field. A sequence $(x_i)$ in a Banach space $X$
is $\lambda$-equilateral if $\lambda>0$ and
$\norm{x_i-x_j}=\lambda$ whenever $i\ne j$. The existence of such a
sequence depends on the norm. Terenzi \cite{T} gave an equivalent norm
on $\ell_1$ for which there is no infinite equilateral set.
Mercourakis and Vassiliadis \cite{MV} proved that every space containing
an isomorphic copy of $c_0$ contains an infinite equilateral set.
Freeman, Odell, Sari and Schlumprecht \cite{FOSS} proved the same
conclusion for uniformly smooth spaces.

\begin{theorem}\label{main}
Let $X$ be an infinite-dimensional Banach space containing no
isomorphic copy of $\ell_1$. There are points $x_1,x_2,\ldots$ in $X$
such that
\[
                 \norm{x_i-x_j}=1 \qquad (i\ne j).
\]
\end{theorem}

It follows that an infinite-dimensional Banach space with no infinite
equilateral set must
be $\ell_1$-saturated, that is, each of its infinite-dimensional closed
subspaces must contain a copy of $\ell_1$. In particular,
Theorem~\ref{main} applies to every infinite-dimensional reflexive
space, since reflexivity passes to closed subspaces and $\ell_1$ is
not reflexive. This also gives the assertion for complex reflexive
spaces by restriction of scalars.

We write $\lim_{i<j} d_{ij}=\lambda$ if for each $\varepsilon>0$ there
is an $m$ such that $|d_{ij}-\lambda|<\varepsilon$ for $m\le i<j$.
The result we prove about individual sequences has no assumption on
the ambient space.

\begin{theorem}\label{pert}
Let $(z_j)$ be a normalized weakly null sequence in a Banach space
$X$ and suppose that
\[
                    \lim_{i<j}\norm{z_i-z_j}=\lambda>1.
\]
For every sequence $(\varepsilon_i)$ of positive numbers there are
$n_1<n_2<\cdots$ and a weakly null $\lambda$-equilateral sequence
$(x_i)$ in $[z_j]$, the closed linear span of the $z_j$, such that
\[
                       \norm{x_i-z_{n_i}}<\varepsilon_i
                       \qquad(i\in\N).
\]
\end{theorem}

As in \cite{FOSS}, we pass to a subsequence and use the function
$f(x)=\lim_j\norm{x-z_j}$. For a finite equilateral set
$\{a_1,\ldots,a_k\}$ we keep the equations $f(a_i)=\lambda$.
The additional freedom in the proof is to translate all the points
by the same vector. This leaves their distances unchanged. We first
choose a translation on the common level set where the subgradients
can be controlled in the directions $z_j$. After adjoining a point
near $z_j$, we make one more translation to put the new point on
the level set as well. The two translations can be made arbitrarily
small.

\section{Common level sets}

Let $E$ be a separable Banach space and let $f:E\to\R$ be convex
and $1$-Lipschitz. Write
\[
 \partial f(x)=\{\phi\in E^*: f(y)\ge f(x)+\phi(y-x)
                              \text{ for every }y\in E\}.
\]
These are nonempty weak$^*$ compact convex subsets of $B_{E^*}$,
by the supporting hyperplane theorem and the Lipschitz bound.
The graph of $\partial f$ is closed for norm convergence in $E$
and weak$^*$ convergence in $B_{E^*}$, as follows by passing to the
limit in the defining inequality.

Use the maximum norm on $\R^k$ and its induced matrix norm. Let
$V:\R^k\to E$ be linear. We view $\phi V$ as a row vector.
For $a=(a_1,\ldots,a_k)$ put
\[
 \mathcal M(a,V)=
 \left\{
 \begin{pmatrix}\phi_1V\\ \vdots\\ \phi_kV\end{pmatrix}
 :\ \phi_i\in\partial f(a_i),\quad 1\le i\le k
 \right\}.
\]
The rows are chosen independently. We call $a$ regular for $V$ if
every matrix in $\mathcal M(a,V)$ is invertible.

We record two consequences of this definition. If $a$ is regular
for $V$, we can choose compact convex row sets $D_i\subset(\R^k)^*$
and constants $r>0$, $K\ge1$ so that
\begin{align}
 \phi V&\in D_i
 &&\bigl(\norm{x-a_i}<r,\ \phi\in\partial f(x)\bigr),\label{rows}\\
 \norm{M^{-1}}&\le K
 &&\bigl(M\in\mathcal D\bigr), \label{inv}
\end{align}
where $\mathcal D$ consists of all matrices with $i$-th row in $D_i$.
Indeed, one can take small closed convex neighbourhoods of the
compact convex sets $\{\phi V:\phi\in\partial f(a_i)\}$. Compactness
and regularity give \eqref{inv}, and \eqref{rows} follows from the
closed graph property and weak$^*$ compactness. In particular
$\mathcal D$ is convex.

\begin{lemma}\label{chart}
Suppose $f(a_i)=\lambda$ for $1\le i\le k$ and $a$ is regular for $V$.
Let $r,K,\mathcal D$ be as above.
For any $b_i$ with $f(b_i)=\lambda$ and $\norm{b_i-a_i}<r/2$, set
\[
               H_b(v)=\bigl(f(b_i+Vv)-\lambda\bigr)_{i=1}^k.
\]
On every closed ball $\norm{v}\le\rho$ with $\rho>0$ and $\norm{V}\rho<r/2$,
\begin{equation}\label{colip}
 H_b(v)-H_b(v')=M(v-v')\quad\text{for some }M\in\mathcal D.
\end{equation}
Every continuous map from this ball to $\R^k$ at uniform distance less than
$\rho/K$ from $H_b$ has a zero in its interior.

For all sufficiently small $h\in E$ there is a continuous choice
$v(h)$ with $v(0)=0$ such that
\begin{equation}\label{correction}
 f(b_i+h+Vv(h))=\lambda \quad(1\le i\le k),
 \qquad \norm{v(h)}\le K\norm{h}.
\end{equation}
\end{lemma}

\begin{proof}
The subgradient inequalities at $b_i+Vv'$ and $b_i+Vv$ bound the
$i$-th difference from below and above by evaluations of rows in
$D_i$ on $v-v'$. Interpolating separately in each row gives
\eqref{colip}. In particular
$\norm{H_b(v)}\ge\norm{v}/K$. Fix $M_0\in\mathcal D$.
For $v\ne0$, every point of the segment joining $H_b(v)$ to
$M_0v$ is of the form $Mv$ for some $M\in\mathcal D$. Thus the
Brouwer degree at zero is $\operatorname{sign}\det M_0$. The stated
perturbations preserve this degree, by the straight-line homotopy
on the boundary.

Replacing $b_i+Vv$ by $b_i+h+Vv$ changes the map by at most
$\norm{h}$. For small $h$ the shifted arguments stay in the balls
in \eqref{rows}. The same row interpolation therefore gives uniqueness
of the zero in the ball. Comparing the equations for $h$ and $h'$
gives $\norm{v(h)-v(h')}\le K\norm{h-h'}$, as required.
\end{proof}

The next lemma is the point at which weak convergence enters. Only
one subgradient at each point is initially available for the estimate.
The conclusion holds for every subgradient along a short curve.

\begin{lemma}\label{curve}
In the setting of Lemma~\ref{chart}, let $z_m\wt0$ with
$\norm{z_m}=1$. Given $\gamma>0$ and $0<d<r/2$, there are
$w\in E$ with $\norm{w}<d$, a number $\tau>0$ and an integer $m_0$
with the following properties. Put $b_i=a_i+w$. For each $m\ge m_0$
there is a continuous curve
\[
 u_m(t)=t z_m+q_m(t),\qquad -\tau\le t\le\tau,\qquad q_m(0)=0,
\]
such that, for $1\le i\le k$,
\begin{align}
 f(b_i+u_m(t))&=\lambda,\qquad \norm{w+u_m(t)}<d,\label{level}\\
 \norm{q_m(t)-q_m(s)}&\le\gamma |t-s|,\label{flat}\\
 |\phi(z_m)|&\le\gamma
 \quad\bigl(|t|<\tau,\ \phi\in\partial f(b_i+u_m(t))\bigr).
 \label{allrows}
\end{align}
\end{lemma}

\begin{proof}
Choose $\delta>0$ so that $\norm V K\delta\le\gamma$.
The set
\[
 S=\{p\in E:\norm p<d,\ f(a_i+p)=\lambda\ (1\le i\le k)\}
\]
is nonempty and relatively open in a closed subset of $E$, so it
is a Baire space. For $N\in\N$ let $S_N$ consist of the $p\in S$
such that for each $i$ there is a $\phi_i\in\partial f(a_i+p)$ with
\[
                  |\phi_i(z_m)|\le\delta\quad(m\ge N).
\]
Each $S_N$ is relatively closed. Indeed, along a convergent sequence
of points one can pass to a common weak$^*$ convergent subsequence
of the finitely many witnessing functionals, since $E$ is separable.
All the inequalities pass to the limit. Weak nullity gives
$S=\bigcup_N S_N$. Choose $w\in S$ and $\sigma>0$ such that
\[
                  S\cap B(w,\sigma)\subset S_{m_0},
                  \qquad \norm w+\sigma<d
\]
for some $m_0$, where $B(w,\sigma)$ is the open ball.

Apply \eqref{correction} at $b_i=a_i+w$ with $h=t z_m$ and write
$v_m(t)=v(tz_m)$, $q_m(t)=Vv_m(t)$. A common $\tau>0$ works for all
$m$ since $\norm{z_m}=1$ and
$\norm{u_m(t)}\le (1+\norm V K)|t|$. Taking $\tau$ smaller if
necessary gives $w+u_m(t)\in S_{m_0}$ throughout the interval.

Fix $m\ge m_0$ and put $\Delta=v_m(t)-v_m(s)$. Use the witnessing
functionals at $w+u_m(s)$ and $w+u_m(t)$, respectively. Since the
two function values agree, their restrictions $R_i^s,R_i^t$ to
$V$ satisfy
\[
 R_i^s\Delta\le\delta|t-s|,\qquad
 R_i^t\Delta\ge-\delta|t-s|.
\]
The interval with endpoints $R_i^s\Delta$ and $R_i^t\Delta$ meets
$[-\delta|t-s|,\delta|t-s|]$. Choosing a convex combination in
each row gives $M\in\mathcal D$ with
$\norm{M\Delta}\le\delta|t-s|$. This proves \eqref{flat}.

Finally, fix an interior $t$ and any $\phi\in\partial f(b_i+u_m(t))$.
For sufficiently small $h>0$, \eqref{level} gives
\[
 0\ge \phi\bigl(u_m(t\pm h)-u_m(t)\bigr)
   =\pm h\phi(z_m)+\phi\bigl(q_m(t\pm h)-q_m(t)\bigr).
\]
Using both signs and \eqref{flat} proves \eqref{allrows}.
\end{proof}

\section{Adjoining a point}

Pass to a subsequence in Theorem~\ref{pert} so that
\begin{equation}\label{type}
             f(x)=\lim_{m\to\infty}\norm{x-z_m}
             \qquad (x\in E)
\end{equation}
exists, where $E$ is the closed span of the original sequence.
This follows by diagonal selection on a countable dense set and
the common Lipschitz bound, which also gives uniform convergence
on compact subsets of $E$. We retain the notation $z_m$ for this
subsequence. The function $f$ is convex and $1$-Lipschitz, and
\begin{equation}\label{gap}
              f(0)=1,\qquad \lim_m f(z_m)=\lambda>1.
\end{equation}
The second assertion follows by taking the limit in the later index
in the hypothesis of Theorem~\ref{pert}.

\begin{proposition}\label{extend}
Suppose $a_1,\ldots,a_k$ are $\lambda$-equilateral, $f(a_i)=\lambda$
for each $i$, and $a$ is regular for $V:\R^k\to E$.
For every $\varepsilon>0$ and $M_*\in\N$ there are $m>M_*$ and
a $\lambda$-equilateral tuple $a'_1,\ldots,a'_{k+1}$ such that
\[
 f(a'_i)=\lambda\quad(1\le i\le k+1),\qquad
 \max_{i\le k}\norm{a'_i-a_i}<\varepsilon,\qquad
 \norm{a'_{k+1}-z_m}<\varepsilon .
\]
This tuple is regular for the map $(v,t)\mapsto Vv+t z_m$.
\end{proposition}

\begin{proof}
Fix $r,K,\mathcal D$ as in \eqref{rows}--\eqref{inv} and put
$c=(\lambda-1)/2$. Choose $\gamma>0$ so small that
\begin{equation}\label{small}
       \gamma<c/2,\qquad \norm V K\gamma<c/2.
\end{equation}
Apply Lemma~\ref{curve} with $0<d<\min\{\varepsilon,r/2\}$.
Keep the resulting points $b_i=a_i+w$ fixed.

\smallskip
\noindent\emph{The distance equations.}
Fix a ball of positive radius as in Lemma~\ref{chart}. On this ball the maps
\[
        v\longmapsto
        \bigl(\norm{b_i+Vv-z_m}-\lambda\bigr)_{i=1}^k
\]
converge uniformly to $H_b$ by \eqref{type}. For all large $m$
they have zeros $p_m$ in the ball. By \eqref{colip},
$\norm{p_m}\le K\norm{H_b(p_m)}\to0$. Consequently
\[
       y_m=z_m-Vp_m,\qquad
       \norm{b_i-y_m}=\lambda,\qquad \norm{y_m-z_m}\to0 .
\]
In particular $f(y_m)\to\lambda$.

\smallskip
\noindent\emph{The remaining level equation.}
Write $g_m(t)=f(y_m+u_m(t))$. By reducing $\tau$ and discarding
finitely many $m$, we may assume that
\[
        \norm{y_m+u_m(t)-z_m}<c/4,\qquad
        |f(z_m)-\lambda|<c/4
        \qquad (|t|\le\tau).
\]
Here we used $\norm{u_m(t)}\le(1+\gamma)|t|$.
For $x=y_m+u_m(t)$ and every $\psi\in\partial f(x)$ we obtain
\begin{equation}\label{newrow}
 \psi(z_m)\ge f(x)-f(0)-\norm{x-z_m}
      \ge f(z_m)-1-2\norm{x-z_m}>c .
\end{equation}
Using a subgradient at $y_m+u_m(s)$ and \eqref{flat} gives
\[
              g_m(t)-g_m(s)\ge(c-\gamma)(t-s)
              \qquad(-\tau\le s<t\le\tau).
\]
Since $g_m(0)\to\lambda$, there is, for each sufficiently large $m$,
a $t_m\in(-\tau,\tau)$ with $g_m(t_m)=\lambda$ and
\[
            |t_m|\le\frac{|g_m(0)-\lambda|}{c-\gamma}\longrightarrow0 .
\]
Set
\[
       a'_i=b_i+u_m(t_m)\quad(i\le k),\qquad
       a'_{k+1}=y_m+u_m(t_m).
\]
The common translation preserves every distance. The level equations
follow from \eqref{level} and the choice of $t_m$. The estimates in
the statement hold for all large $m$.

\smallskip
\noindent\emph{Regularity.}
Any matrix for the enlarged tuple and the indicated map has the form
\[
                   \begin{pmatrix} A&b\\ \ell&\beta\end{pmatrix}.
\]
Here $A\in\mathcal D$ by \eqref{level} and \eqref{rows},
$\norm b_\infty\le\gamma$ by \eqref{allrows},
$\norm{\ell}_{(\R^k)^*}\le\norm V$, and $\beta>c$ by \eqref{newrow}.
Consequently
\[
        \beta-\ell A^{-1}b\ge c-\norm V K\gamma>0 .
\]
This proves invertibility for every choice of rows and completes
the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pert}]
Choose positive numbers $d_j$ such that
$\sum_{j\ge i}d_j<\varepsilon_i$ for each $i$. For example, take
$d_j=2^{-j-1}\min_{i\le j}\varepsilon_i$.

For the first point, let $h_m(s)=f(sz_m)$. These convex functions
satisfy $h_m(0)=1$ and $h_m(1)\to\lambda$. For $0<\alpha<\min\{1,d_1\}$,
\begin{align*}
 h_m(1-\alpha)&\le h_m(1)-\alpha(h_m(1)-1),\\
 h_m(1+\alpha)&\ge h_m(1)+\alpha(h_m(1)-1).
\end{align*}
Thus one can choose $n_1$ and $s>0$ with $|s-1|<d_1$ and
$f(sz_{n_1})=\lambda$. Put $a_1^{(1)}=s z_{n_1}$. Every
$\phi\in\partial f(a_1^{(1)})$ satisfies
$s\phi(z_{n_1})\ge\lambda-1>0$, so this singleton is regular for
$t\mapsto t z_{n_1}$.

Repeated applications of Proposition~\ref{extend} give increasing
indices $n_j$ and regular $\lambda$-equilateral tuples
$(a_i^{(j)})_{i=1}^j$ on the level $f=\lambda$, with
\[
 \norm{a_j^{(j)}-z_{n_j}}<d_j,\qquad
 \norm{a_i^{(j)}-a_i^{(j-1)}}<d_j \quad(i<j).
\]
For each $i$, let $x_i=\lim_{j\to\infty}a_i^{(j)}$.
Completeness gives these limits, and continuity of the norm gives
$\norm{x_i-x_l}=\lambda$ for $i\ne l$. Moreover
\[
          \norm{x_i-z_{n_i}}\le\sum_{j\ge i}d_j<\varepsilon_i .
\]
The tails on the right tend to zero, so $x_i\wt0$.
\end{proof}

\section{Spaces without $\ell_1$}

We use the following spreading model result of Freeman, Odell,
Sari and Zheng \cite[Theorem~4.1, arXiv version]{FOSZ}. If $(u_j)$ is a normalized
weakly null basis of a space containing no copy of $\ell_1$, and
every normalized weakly null block basis generating a spreading
model $(e_i)$ satisfies $\norm{e_1-e_2}=1$, then some subsequence
of $(u_j)$ is equivalent to the unit vector basis of $c_0$.
We need only the two-term instance of the definition of a spreading
model. If $(z_j)$ generates $(e_i)$, then
$\lim_{i<j}\norm{z_i-z_j}=\norm{e_1-e_2}$. In the formulation of
\cite{FOSZ}, apply the defining estimate to $(1,-1,0,\ldots,0)$,
padding the pair with later indices.

\begin{proof}[Proof of Theorem~\ref{main}]
If $X$ contains a copy of $c_0$, the conclusion follows from
\cite[Theorem~2, arXiv version]{MV} by rescaling. Suppose otherwise.
Choose a sequence in $S_X$ with pairwise distances at least $1/2$.
Rosenthal's $\ell_1$ theorem \cite{R} yields a weakly Cauchy
subsequence $(v_j)$. The vectors
\[
              \frac{v_{2j}-v_{2j-1}}{\norm{v_{2j}-v_{2j-1}}}
\]
form a normalized weakly null sequence. By the basic sequence
selection principle \cite{BP}, it has a basic subsequence $(u_j)$.
Its closed span contains neither $\ell_1$ nor $c_0$ isomorphically.

Applying the result of \cite{FOSZ} recalled above to this span, we
obtain a normalized weakly null block basis $(z_j)$ with a spreading
model $(e_i)$ for which $\lambda=\norm{e_1-e_2}\ne1$.
For every $i$, weak lower semicontinuity gives
$\liminf_{j\to\infty}\norm{z_i-z_j}\ge\norm{z_i}=1$. Together
with the two-term limit this yields $\lambda\ge1$, hence
$\lambda>1$. Apply Theorem~\ref{pert} and divide the resulting
sequence by $\lambda$.
\end{proof}

The following consequence shows that the separation constant is
preserved. Put $\sep(z_j)=\inf_{i\ne j}\norm{z_i-z_j}$.

\begin{corollary}\label{separation}
Suppose $(z_j)\subset S_X$ is weakly null and $\sep(z_j)>1$.
There is a weakly null equilateral sequence $(x_i)$ with common
distance at least $\sep(z_j)$ and $\norm{x_i-z_{n_i}}\to0$
for some subsequence $(z_{n_i})$.
\end{corollary}

\begin{proof}
For each $k$ partition $[0,2]$ into finitely many intervals of
length at most $2^{-k}$. Colour pairs of indices by the interval
containing their distance. Successive applications of the infinite
Ramsey theorem give decreasing infinite homogeneous sets, one for
each $k$. A diagonal subsequence has a limiting pairwise distance
$\lambda\ge\sep(z_j)$. Apply Theorem~\ref{pert} with $\varepsilon_i=2^{-i}$.
\end{proof}

Theorem~\ref{pert} also restricts the spreading models of a space
with no infinite equilateral set. Here the space may contain $\ell_1$.

\begin{corollary}
If $X$ contains no infinite equilateral set, every spreading model
generated by a normalized weakly null sequence in $X$ is isometric,
as a basic sequence, to the unit vector basis of $c_0$.
\end{corollary}

\begin{proof}
Let $(z_i)$ generate such a model $(e_i)$. Weak lower semicontinuity
and Theorem~\ref{pert} give $\norm{e_1-e_2}=1$ for every such
model. We recall the argument following Theorem~4.1 in \cite{FOSZ}.
Discarding finitely many terms if necessary, the normalized differences
\[
            \frac{z_{2i-1}-z_{2i}}{\norm{z_{2i-1}-z_{2i}}}
\]
are weakly null and generate the model $(e_{2i-1}-e_{2i})$, since
the denominators tend to one. Iterating, and writing
$\sigma_0=(1)$ and $\sigma_{m+1}=(\sigma_m,-\sigma_m)$ for
concatenation, we get
\[
                \left\|\sum_{i=1}^{2^m}\sigma_m(i)e_i\right\|=1
                \quad (m\ge0).
\]
Each consecutive pair in $\sigma_m$ starting at an odd position
contains both signs for $m\ge1$. Thus every finite sign string
occurs as a subsequence of some $\sigma_m$. A spreading model of a
normalized weakly null sequence is $1$-suppression unconditional.
Indeed, one can delete a term in the limiting norm by replacing
the corresponding vector by a convex combination of arbitrarily
small norm from a sufficiently late tail, choosing the remaining
indices beyond the combination. Convexity and the spreading model
limit give the suppression inequality. Hence all sign sums on
initial segments have norm at most one. Convexity gives the upper
$c_0$ estimate for arbitrary coefficients and suppression onto a
single coordinate gives the reverse estimate.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.

\end{document}